\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=26mm,top=24mm,bottom=26mm]{geometry}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{tikz,booktabs}
\definecolor{inkgreen}{HTML}{106860}
\definecolor{linkblue}{HTML}{135476}
\usepackage[colorlinks=true,allcolors=linkblue,
  pdftitle={Piercing Axis-Parallel Rectangles via Finite Sampling},
  pdfauthor={Aniket Basu Roy}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathcal F}
\newcommand{\G}{\mathcal G}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\code}[1]{{\small\ttfamily #1}}
\newcommand{\tagline}[1]{\par\smallskip\noindent{\bfseries #1}\enspace}
\title{Piercing Axis-Parallel Rectangles\\via Finite Sampling}
\author{Aniket Basu Roy\\
\small Department of Computer Science and Information Systems\\
\small BITS Pilani, K K Birla Goa Campus, India}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Let \(\tau\), \(\tau^*\), and \(\nu\) be the piercing, fractional piercing,
and packing numbers of a nonempty finite family of closed axis-parallel
rectangles in the plane. We prove
\(\tau<27.9091\,\tau^*\le 975.99797246\,\nu<976\,\nu\).
We apply a fractional coloring bound in the sampling argument of Keller
and Zerbib. By varying the mass threshold for a pair of witness points,
we obtain a two-parameter binomial moment bound for finite point
masses. The proof permits repeated rectangles, zero side lengths,
and coincident auxiliary points. For rational input, independent sampling
from an optimal fractional solution gives a Las Vegas algorithm with
the same size guarantee in expected polynomial time. The numerical
bounds on piercing are formalized in Lean~4.
\end{abstract}

\section{Introduction}
How many points suffice to meet a family of rectangles whose largest
pairwise disjoint subfamily has size \(k\)? For intervals on a line the
answer is \(k\). Already five rectangles whose intersection graph is a
cycle can require three points when \(k=2\).
Gy\'arf\'as and Lehel~\cite[Problem~4.3]{gl} asked whether a linear
function of \(k\) suffices in the plane. Zerbib~\cite[Theorem~1]{zerbib}
proved that it does. We study the coefficient in this linear bound.

Let \(\F=(R_i)_{i\in I}\) be a finite indexed family, where
\(R_i=[l_i,r_i]\times[b_i,t_i]\subset\R^2\), \(l_i\le r_i\), and
\(b_i\le t_i\). Equal rectangles are allowed. A piercing set consists
of points anywhere in the plane meeting every rectangle. Each point
costs one. A packing is a subfamily of pairwise disjoint rectangles.
A point in the interior or on the boundary pierces a rectangle, and a
shared corner precludes packing two rectangles together.

Write \(\tau(\F)\) for the minimum piercing size and \(\nu(\F)\) for
the maximum packing size. The fractional piercing number is
\[
 \tau^*(\F)=\inf\left\{\sum_{p\in D}w_p\ \middle|\
 D\subset\R^2\text{ finite},\ w_p\ge0,\
 \sum_{p\in D\cap R_i}w_p\ge1\ \text{for all }i\in I\right\}.
\]
Summing the constraints over a packing gives \(\nu\le\tau^*\).
Giving each point of a piercing set weight one gives \(\tau^*\le\tau\).

\begin{theorem}\label{main}
For every nonempty family \(\F\) as above,
\[
 \tau(\F)<\frac{279091}{10000}\tau^*(\F)
       \le\frac{48799898623}{50000000}\nu(\F)<976\,\nu(\F).
\]
For the empty family all three numbers are zero.
\end{theorem}

The two coefficients have different uses. The bound in terms of
\(\tau^*\) gives weak \(\varepsilon\)-nets of size less than
\(27.9091/\varepsilon\). The bound in terms of \(\nu\), together with
Keller's criterion~\cite[Proposition~7]{keller}, gives the exact
Hadwiger--Debrunner number \(p-q+1\) for \(p\ge q\ge1095\).

\subsection{How the coefficient arises}
Keller and Zerbib~\cite[Lemma~2.10 and pp.~16--17]{kz} bound the
packing number of the rectangles missed by a Poisson sample.
Applying \(\tau^*\le A\nu\) with \(A=1361/3\) to that family, they
obtain \(\tau\le34.1\tau^*\). Fractional coloring gives
\(\tau^*\le(18+12\sqrt2)\nu\)~\cite[Theorem~1 and Corollary~9]{cr}.
Combining these two conclusions yields \(\tau<1193\nu\) for nonempty
families~\cite[p.~8]{cr}.

The choice of \(A\) also affects the sample size. Put \(r=\tau^*(\G)\)
and let \(\G_S\) consist of the members of \(\G\) missed by a sample \(S\).
For sampling multiplier \(h=d+q\) and witness threshold \(d\), where \(d,q>0\), we prove
\begin{equation}\label{tradeoff}
 \E|S|\le hr,\qquad
 \E\tau^*(\G_S)\le \rho r,\qquad
 \rho=\frac{8Ah\sqrt{1+d}}{q\,e^{d/2}\log 5}.
\end{equation}
Here \(\log\) is natural. Following Keller and Zerbib~\cite[pp.~16--17]{kz},
we charge for the sample and the residual family together. For \(c,r>0\)
with \(h+c\rho<c\), some outcome satisfies
\begin{equation}\label{accept}
              |S|+c\tau^*(\G_S)<cr.
\end{equation}
The residual family is then strictly smaller, and induction gives the
rounding factor \(c\). Keller and Zerbib take \(q=2\) and \(h=32\).
Our \href{https://github.com/aniket-basu-roy/rectangle-piercing-lean/tree/2f1d7b51b6629d9a171073f6a50308193405724e}{earlier formalization}
used \(q=2\) and \(h=25.6\) to give \(\tau<977\nu\) for nonempty
families. Here \(q=2.08\), \(h=25.64\), and \(A=34.9706\) allow \(c=27.9091\).

We prove~\eqref{tradeoff} for finite point masses, allowing repeated
atoms and equal heights. For rational input we use rational sampling
probabilities and test~\eqref{accept} by solving the residual linear
program (LP), without computing a maximum packing.

\subsection{Related work}

\tagline{Piercing and packing.}
For large \(\nu\), Rao, Eom, and Kim~\cite[Theorem~1.1]{rao}
obtained \(\tau=O(\nu\log\log\nu\log\log\log\nu)\).
Zerbib's linear bound~\cite[Theorem~1]{zerbib} has coefficient below
\(1.6\cdot10^{11}\). Keller and Zerbib~\cite[Theorem~1]{kz} give a
coefficient below \(15\,468\). The preprint~\cite[Theorem~3]{anon}
gives \(\tau^*\le1270\nu\) and \(\tau\le38\tau^*\). Its construction
uses pairs of auxiliary points and a list of vertical extensions.
It resamples until the residual fractional optimum is less than
one twentieth of the current value~\cite[Lemma~19]{anon}.

\tagline{The clique relaxation.}
With unit rectangle profits, the fractional packing LP with clique
constraints has value \(\tau^*\) by Lemma~\ref{transfer}.
For arbitrary nonnegative rectangle profits, Gajjala, Raman, and
Ray~\cite[Theorem~3]{grr} prove a gap bound of \(2^{18}\).
Their Sections~14--16 use crossing labels and local depth bounds,
divide remaining mass in proportion to incoming weight, and sum
conflicts across scales~\cite[Lemmas~31--32 and (27)--(28)]{grr}.
The unit-profit analysis in~\cite[Sections~6--8]{anon} changes the
eligibility intervals. Gajjala, Khan, Raman, and Ray's revision
\cite[Theorems~1--3 and Corollary~7]{gkrr} gives linear coloring, a
constant weighted LP gap, and a \((2+\varepsilon)\)-approximation
relative to the integral optimum. We use the fractional coloring bound
of~\cite{cr}, proved by assigning rates on horizontal slices.

\tagline{Algorithms.}
For \(n\) rectangles, Agarwal et al.~\cite[full version, Theorem~3.10]{agarwal}
give an \(O(\log\log\tau)\)-approximation in expected \(O(n\log^7 n)\) time.
For boxes in fixed dimension \(d\), Bhore and Chan~\cite[full version, Theorem~2.2]{bhore}
give an \(O_{d,\delta}(\log\log\tau)\)-approximation in \(O(n^{1+\delta})\)
time for every fixed \(\delta>0\).

For unrestricted planar piercing, let \(j=\lfloor\log_{32}\tau^*\rfloor\)
on nonempty inputs. Govindarajan and Sreesankar~\cite[Theorems~1.2--1.3]{gs}
give a Las Vegas algorithm returning at most \(655.3\tau^*+j+1<657\tau\)
points. It accepts a round when the residual LP value falls below
\(r/32\) and solves at most \(2j+3\) LPs in expectation. Their deterministic
polynomial-time algorithm returns at most \(2178.3\tau^*+j+1<2180\tau\)
points by conditional expectations and dynamic programming over
guillotine-separable configurations. Our randomized test~\eqref{accept}
also solves the residual LP, with a threshold that depends on sample size.
We give no deterministic implementation of this test.

\tagline{Examples.}
Chen and Dumitrescu~\cite[Sections~3--4 and Theorem~4]{chenD} describe
examples with \((\nu,\tau)=(2,3),(3,5),(4,7)\), crediting Wegner with
the first \((3,5)\) construction. Jel\'{\i}nek's construction in
Correa et al.~\cite[Theorem~4 and Figure~7]{correa} gives
\(\tau\ge2\nu-4\) even when a line of slope \(-1\) meets every member.
For horizontal and vertical segments both \(\tau^*/\nu\) and
\(\tau/\nu\) can approach two~\cite[Corollaries~1--3]{segment}.
Indeed, the clique covers in that formulation correspond to piercings
by the common-point property used in Lemma~\ref{transfer}.
For rectangles, Ajwani et al.~\cite[Theorem~1.1]{ajwani} and
Bal~\cite[Theorem~3]{bal} give examples reaching \(5/2-o(1)\), disproving
Wegner's proposed inequality \(\tau\le2\nu-1\).
Wu and Yao~\cite[Corollary~1.2]{wu} obtain \(35/13-o(1)\) for
triangle-free families. For unrestricted families,
\cite[Theorem~2]{anon} and Keller~\cite[Theorem~1 and pp.~6--7]{keller}
give \(\tau\ge\tau^*\ge(9/2-o(1))\nu\).

\tagline{Restrictions and weak nets.}
If points must lie in a prescribed finite set \(P\) meeting every
member, the relevant packing number \(\nu_P\) counts pairwise
disjoint traces \(R_i\cap P\). Rao~\cite[Theorem~1.4]{raoTrace} proves
\(\tau_P\le24\nu_P\log_2(2\nu_P)\) for nonempty families, where
\(\tau_P\) is the minimum number of points of \(P\) needed. Two
overlapping rectangles can have disjoint traces if \(P\) avoids their
intersection. Theorem~\ref{main} concerns unrestricted points.

For positive-area rectangles of aspect ratio at most \(a\),
Chudnovsky, Spirkl, and Zerbib~\cite[Theorem~10 and Corollary~12]{csz}
prove \(\tau\le(14+2a^2)\nu\) and obtain weak \(\varepsilon\)-nets
of size \(O_a(1/\varepsilon)\). Corollary~\ref{weak} below allows
arbitrary side lengths. For boxes in fixed dimension \(d\ge3\) on finite
point sets, the corresponding worst-case size is
\(\Theta_d(\varepsilon^{-1}\log\log(1/\varepsilon))\) as
\(\varepsilon\to0\). See Aronov, Ezra, and Sharir~\cite{aes} and
Ezra~\cite{ezra} for upper bounds, and
Keller~\cite[Theorem~1.1 and Corollary~1.2]{kellerWeak} for the lower bound.

\section{The fractional cost of each subfamily}
\begin{lemma}\label{transfer}
For any subfamily \(\G\subseteq\F\), an optimal fractional piercing
exists on the product \(D_0\) of the left and bottom endpoint sets of
\(\G\). Moreover,
\[
  \tau^*(\G)\le (18+12\sqrt2)\nu(\G)\le A\nu(\G),
  \qquad A=\frac{174853}{5000}.
\]
\end{lemma}
\begin{proof}
The empty case is immediate. For a point piercing at least one rectangle of \(\G\),
move it to the maximum left and bottom endpoints of the members it meets.
Both coordinates weakly decrease while respecting all these lower
endpoints. Merge masses and discard unused mass. Thus \(D_0\) suffices,
and the finite LP attains its optimum by compactness of bounded cost
sublevels and feasibility of the lower left corners.

By finite linear programming duality, \(\tau^*(\G)\) is the maximum
of \(\sum_{i\in\G}z_i\) over nonnegative weights satisfying
\(\sum_{i\in\G:p\in R_i} z_i\le1\) at all grid points \(p\). We
identify \(\G\) with its set of indices. The same inequalities hold
throughout the plane by the grid move. Every nonempty clique of the intersection graph has a common point.
Indeed, on each axis the maximum lower endpoint is at most every upper
endpoint. Conversely, all rectangles through a point form a clique.
The dual is therefore exactly the unit-profit clique LP
of~\cite[Corollary~9]{cr}. We include the replication step
used in the formal proof, following the connection in~\cite{cv}.

For each positive integer \(N\), replace index \(i\) by
\(\lfloor Nz_i\rfloor\) copies. By the point constraints, at most \(N\) copies contain
any point, so the clique number is at most \(N\).
By~\cite[Theorem~1]{cr}, there are independent classes of copies of
total nonnegative weight at most \((18+12\sqrt2)N\) covering each copy
to weight one. Each class projects injectively to a packing since
copies of the same rectangle intersect. Summing coverage gives
\[
 N\sum_i z_i-|\G|\le\sum_i\lfloor Nz_i\rfloor
       \le (18+12\sqrt2)N\nu(\G).
\]
This holds also for zero copies. Divide by \(N\) and let \(N\) grow.
The final comparison follows from \(A>18\) and \((A-18)^2>288\).
\end{proof}

\section{A binomial moment bound for point masses}\label{sampling}
Fix a nonempty family \(\G\) and a feasible fractional piercing \(w\)
on a finite set \(D\), of total mass \(r\). Given \(d,q>0\), put \(h=d+q\) and
\[
 x_p=hw_p,\quad x(U)=\sum_{p\in U\cap D}x_p,\quad m=x(D)=hr,\quad
 b=(1+d)e^{-d}.
\]
Thus \(x(R)\ge h\) for every \(R\in\G\). Independently declare each
\(p\in D\) vacant with probability \(e^{-x_p}\). Write \(E\) for the
vacant set, and \(T=\nu(\G_{D\setminus E})\) for the maximum number of
pairwise disjoint rectangles missed by the occupied points.

\begin{lemma}[Finite-support moment bound]\label{momentLemma}
For each integer \(k\ge0\),
\begin{equation}\label{mom}
 \E\binom Tk\ \le\ \frac{u^{2k}}{(k!)^2},
 \qquad u=\frac{2m\sqrt b}{q}.
\end{equation}
\end{lemma}

For \(q=2\) this gives the finite analogue of Keller and Zerbib's
density estimate~\cite[Lemma~2.10, (15)]{kz}. We count weighted tuples on \(D\).
The proof uses only the pattern of vacant points. In particular,
\(e^{-x_p}\) is the probability of zero arrivals at \(p\) under
Poisson sampling of intensity \(x_p\).

\subsection{Counting pairs inside a heavy rectangle}
A \emph{witness} for an ordered pair \(a,z\in D\) is a closed rectangle
\(W\) containing both points, with horizontal projection exactly the
interval spanned by their first coordinates, and with \(x(W)\ge d\).
It need not be in \(\G\). Call the pair \emph{good in \(R\)} if it has
a witness contained in \(R\). Its weight is \(x_a x_z\), also when
\(a=z\). A witness is vacant if \(W\cap D\subseteq E\).

\begin{lemma}\label{row}
Let \(R\) be a rectangle and \(U\subseteq D\cap R\). If \(x(U)\ge d+s\)
for \(s\ge0\), the total weight of good ordered pairs in \(U^2\)
is at least \(s^2\).
\end{lemma}
\begin{proof}
Induct on \(|U|\). The case \(s=0\) is immediate. Choose a leftmost
point \(a\in U\) and put \(t=x_a\). The bad partners of \(a\) in \(U\)
have mass at most \(d\). Indeed, if any exist, take a rightmost one
\(z\). The strip from \(a\) to \(z\) of full height in \(R\) contains
all the bad partners. Its mass is less than \(d\), since otherwise
it witnesses \((a,z)\). See Figure~\ref{geometry}(a).

The good pairs with first entry \(a\) therefore have total weight
at least \(ts\). This suffices if \(t\ge s\). Otherwise apply induction
to \(U\setminus\{a\}\) with \(s-t\), still measuring witnesses on \(D\).
Restoring the row and column of
\(a\) contributes at least \(2ts-t^2\), since only the diagonal pair
can be counted twice. The sum is at least
\((s-t)^2+2ts-t^2=s^2\). The argument permits equal coordinates and
zero masses.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1.02cm,y=1cm,font=\small, line width=.65pt]
\begin{scope}
 \fill[linkblue!11] (.75,.12) rectangle (3.12,2.82);
 \draw[black!70] (.06,.12) rectangle (5.91,2.82);
 \draw[linkblue] (.75,.12)--(.75,2.82) (3.12,.12)--(3.12,2.82);
 \node at (5.58,2.5) {\(R\)};
 \node[linkblue] at (1.94,2.41) {\(x(W)<d\)};
 \foreach \xx/\yy in {1.32/1.67,2.39/.59,2.06/1.27,1.63/.98,4.22/.55,4.9/2.18,4.41/1.35,5.38/.99}
   \fill[black!60] (\xx,\yy) circle (1.5pt);
 \fill[linkblue] (.75,.79) circle (2.4pt) node[left] {\(a\)};
 \fill[linkblue] (3.12,1.77) circle (2.4pt) node[right] {\(z\)};
 \node at (2.98,-.29) {(a) The rightmost bad partner};
\end{scope}
\begin{scope}[xshift=7.45cm]
 \fill[linkblue!10] (.31,.51) rectangle (4.08,2.41);
 \draw[linkblue] (.31,.51) rectangle (4.08,2.41);
 \draw[inkgreen,fill=inkgreen!10,fill opacity=.55] (1.81,1.41) rectangle (5.47,1.98);
 \draw[densely dashed,black!65] (4.08,0)--(4.08,2.98);
 \fill[linkblue] (.31,2.41) circle (2.25pt) node[above] {\(u\)};
 \fill[linkblue] (4.08,.51) circle (2.25pt) node[below right] {\(v\)};
 \fill[inkgreen] (1.81,1.41) circle (2.25pt) node[below] {\(w\)};
 \fill[inkgreen] (5.47,1.98) circle (2.25pt) node[above] {\(w'\)};
 \draw[black,fill=white,thick] (4.08,1.41) circle (2.8pt);
 \node at (2.95,-.29) {(b) An intervening active opener};
\end{scope}
\end{tikzpicture}
\caption{In (a), the shaded strip \(W\) contains every bad partner
of \(a\) in \(U\). In (b), closing \(v\) with \(u\) would skip the
active point \(w\). The two pair boxes would both contain the marked
point \((v_x,w_y)\) on the sweep line.}
\label{geometry}
\end{figure}

\subsection{The probability of a vacant witness}
A pair may have many possible witnesses. To bound the probability that
some witness is vacant, we first consider a one-dimensional event.

\begin{lemma}\label{interval}
Let finitely many labeled atoms on a line have nonnegative masses
\(t_i\). Each atom is independently vacant with probability \(e^{-t_i}\).
For every fixed height \(y\) and threshold \(s\ge0\), the probability
that some closed interval containing \(y\) has mass at least \(s\) and
only vacant atoms is at most \((1+s)e^{-s}\).
\end{lemma}
\begin{proof}
For \(s=0\) the bound is one. A vacant interval starting at \(y\)
and extending upwards has probability at most \(e^{-s}\) of reaching
mass \(s>0\). Order the atoms on or above \(y\) by increasing height.
The shortest prefix reaching \(s\), if it exists, must be entirely
vacant. Ties may be ordered arbitrarily since a closed interval includes
all atoms at its upper endpoint.

Now induct on the number of atoms, simultaneously for every \(s\).
If no atom is below \(y\), the prefix bound suffices. Otherwise expose
one of the highest atoms strictly below \(y\), of mass \(t\).
If it is occupied, an admissible interval cannot include any atom
below \(y\), even one tied with the exposed atom. If it is vacant,
delete it. The same interval in the remaining instance has lost
at most \(t\) units of mass. For \(t\le s\), independence and induction
bound the probability by
\[
 (1-e^{-t})e^{-s}+e^{-t}(1+s-t)e^{-(s-t)}
 \le (1+s)e^{-s}.
\]
For \(t>s\) use one as the conditional bound after deletion to get
\(e^{-s}+e^{-t}(1-e^{-s})\le(1+s)e^{-s}\).
Both inequalities use \(1-e^{-v}\le v\) for \(v\ge0\).
\end{proof}

For a fixed pair, restrict the atoms to the vertical strip spanned by
its first coordinates and project them onto the vertical axis, keeping
their labels. A vacant witness gives a vacant interval of mass at least
\(d\) through the first point's height. Lemma~\ref{interval} bounds the
probability by \(b\). Requiring the interval also to contain the second
height can only reduce it.

\tagline{Disjoint occurrence.}
For \(k\) specified pairs the probability that they admit pairwise
disjoint vacant witnesses is at most \(b^k\). Indeed, each witness
certifies its event by the vacant coordinates it contains. The events
are increasing in \(E\), and disjoint rectangles give disjoint
certificates. Apply the van den Berg--Kesten inequality
\cite[Theorem~3.3, (3.4)]{bk} iteratively, using the union of the first
\(j\) certificates to certify their disjoint occurrence.

For completeness, here is the finite argument used in Lean. For
increasing events \(A,B\) on subsets of \(V\), write
\(C(A,B)(S)\) if disjoint \(X,Y\subseteq S\) satisfy \(A(X)\) and
\(B(Y)\). First,
\begin{equation}\label{bkcount}
 \#\{S\subseteq V:C(A,B)(S)\}
 \le\#\{S\subseteq V:A(S),\ B(V\setminus S)\}.
\end{equation}
Induct on \(|V|\), the empty case being immediate. Split off \(i\in V\)
and put \(A_0(S)=A(S)\), \(A_1(S)=A(S\cup\{i\})\) on the smaller ground
set, and similarly for \(B\). Occurrence at \(S\) implies both
\(C(A_1,B_0)(S)\) and \(C(A_0,B_1)(S)\). Occurrence at \(S\cup\{i\}\)
implies at least one of them since at most one certificate uses \(i\).
The sum of these two smaller counts therefore bounds the left side.
Induction bounds their sum by the two parts of the right side.

For two independent samples from the same product law, condition on
their intersection \(J\) and symmetric difference \(V\). The samples
are \(J\cup S,J\cup(V\setminus S)\) for a uniform \(S\subseteq V\).
If disjoint occurrence holds in the first sample, removing \(J\) from
the two certificates gives disjoint occurrence on \(S\) for the events
\(A(J\cup\,\cdot\,),B(J\cup\,\cdot\,)\).
Applying~\eqref{bkcount} and averaging bounds its probability by the
probability of \(A\) in the first sample and \(B\) in the second, namely
\(\Prob(A)\Prob(B)\).

\subsection{Pairings and the moment estimate}
\begin{proof}[Proof of Lemma~\ref{momentLemma}]
Fix the vacant set \(E\). For each tuple of \(2k\) points of \(D\),
group consecutive entries into ordered pairs. Give the tuple the product
of its entries' masses, with multiplicities. Let \(Z_k(E)\) be the sum
of weights of tuples admitting pairwise disjoint vacant witnesses.
Each tuple counts once, regardless of the number of choices of witnesses.

\tagline{Lower bound.}
Choose a maximum packing of the missed rectangles. Assign the \(k\)
labeled pairs injectively to its \(T\) members. Inside each assigned
rectangle, require the pair to be good. Its witness is vacant.
Lemma~\ref{row} with \(U=D\cap R\) and \(s=q\) gives total weight
at least \(q^2\) per pair. Distinct injections count disjoint sets of
tuples, since the same first entry cannot belong to two disjoint
rectangles. Thus
\begin{equation}\label{low}
                  Z_k(E)\ge \binom Tk k!\,(q^2)^k .
\end{equation}
For \(k>T\) the right side vanishes. For \(k=0\) the empty tuple
has weight one.

\tagline{Upper bound.}
We use the pairing count of~\cite[proof of Lemma~2.10]{kz}.
Fix \(2k\) labeled points, retaining distinct labels even at coincident
locations. A pair box is the smallest closed rectangle containing its
two points. We count pairings with disjoint pair boxes. Order the
points by first coordinate, breaking ties by label, and use an analogous
total order by height. Keep both orders fixed while permuting the points.

Sweep in the first order. Each pair opens at its first endpoint and
closes at its second. Record the \(k\) opening positions and, at each
close, one bit specifying on which side of the closer its mate lies
in the height order. The mate must be the nearest still active opener
on that side. Indeed, if \(v\) closes with \(u\) and a different active
opener \(w\) lies between them in height order, the point
\((v_x,w_y)\) lies in both boxes, as in Figure~\ref{geometry}(b).
The inequalities are weak, so this also excludes ties. These data
therefore reconstruct the pairing.

There are at most \(\binom{2k}{k}2^k\) pairings. Each has \(k!2^k\)
assignments to ordered pair slots with orientations. Since a witness
contains its pair box, the fraction of labeled permutations that can
contribute is at most
\[
        \frac{\binom{2k}{k}2^k k!\,2^k}{(2k)!}=\frac{4^k}{k!}.
\]
For every such permutation the disjoint occurrence bound is \(b^k\).
Permuting the slots is a bijection of \(D^{2k}\) preserving product
weights, even when entries repeat. Averaging over all permutations
and using the total weight \(m^{2k}\) gives
\[
      \E Z_k \le \frac{4^k}{k!}\,b^k m^{2k}.
\]
Taking expectations in~\eqref{low} and dividing by \(k!(q^2)^k\)
proves~\eqref{mom}. The factor \(4^k\) in the upper bound is
independent of the threshold, giving the multiplier \(2/q\) in \(u\).
\end{proof}

\section{Rounding and strict descent}\label{descent}
Keep the notation of Section~\ref{sampling}. We now sample a set
\(S\) using the fractional weights. The exponential probabilities of
the previous section enter only in the analysis.
\begin{lemma}\label{estimate}
Independently include each \(p\in D\) in \(S\) with probability
\(\min(1,x_p)\). Then \eqref{tradeoff} holds for
\(r=\sum_{p\in D}w_p\) and all \(d,q>0\) with \(h=d+q\) and \(A=174853/5000\).
In particular, for \(h=25.64\), \(q=2.08\), and \(d=23.56\),
\[
 \E|S|\le hr,\qquad \E\tau^*(\G_S)\le\frac{81303}{1000000}r.
\]
\end{lemma}
\begin{proof}
The first estimate follows by summing the inclusion probabilities.
For the second, use Lemma~\ref{momentLemma} with \(u=2m\sqrt b/q\).
As in~\cite[proof of Theorem~1, pp.~16--17]{kz}, we expand \(5^T\)
and bound the sum by a square with nonnegative cross terms,
\[
 \E 5^T=\sum_{k\ge0}4^k\E\binom Tk
 \le\sum_{k\ge0}\frac{(2u)^{2k}}{(k!)^2}
 \le\left(\sum_{k\ge0}\frac{(2u)^k}{k!}\right)^2=e^{4u}.
\]
The expansion terminates at \(|\G|\). Jensen gives \(\E T\le4u/\log 5\).
Since \(\min(1,x_p)\ge1-e^{-x_p}\), coupling through the same independent uniforms makes \(S\)
contain the occupied set. Thus the residual \(\G_S\) has packing number at
most \(T\). The formal proof uses the equivalent coordinatewise monotonicity
of the finite expectation. Applying Lemma~\ref{transfer} for each realization yields
\[
 \E\tau^*(\G_S)\le A\,\E\nu(\G_S)
 \le \frac{4Au}{\log5}=\rho r .
\]
All decimals denote exact rationals. For the indicated \(d,q\),
\(\sqrt{1+d}<4.95581\) by squaring. Positive partial sums give
\[
 e^{11.78}>\sum_{j=0}^{30}\frac{11.78^j}{j!}>130613,\qquad
 \log 5>2\sum_{j=0}^{11}\frac{(2/3)^{2j+1}}{2j+1}>1.60943 .
\]
The logarithm estimate uses \(\log 5=2\operatorname{arctanh}(2/3)\).
Substitution in~\eqref{tradeoff} yields
\[
 \rho<\frac{8Ah\cdot4.95581}{q\cdot130613\cdot1.60943}
 =\frac{7935014509159}{97598651702500}<0.081303 .\qedhere
\]
\end{proof}

\tagline{Choice of threshold.}
For fixed \(h\), increasing \(q\) raises the guaranteed pair mass \(q^2\)
and lowers the witness threshold \(d=h-q\). The tradeoff in~\eqref{tradeoff}
can be seen from
\[
 \frac{\partial}{\partial q}\log\rho=\frac{d}{2(1+d)}-\frac1q.
\]
For \(h>2\) this is negative at \(q=2\). At \(h=25.64\) it changes
from negative to positive between \(2.08\) and \(2.09\), which motivates
our choice. The proof needs only the rational bounds above.

\begin{proof}[Proof of Theorem~\ref{main}]
Given a nonempty \(\G\), take an optimal grid solution of cost
\(r=\tau^*(\G)\) by Lemma~\ref{transfer}. Apply the sampling rule
with \(h=25.64\), \(q=2.08\), and \(d=23.56\).
Let \(c=27.9091\) and \(Y=|S|+c\tau^*(\G_S)\). By Lemma~\ref{estimate},
\begin{equation}\label{price}
 \E Y\le(h+0.081303c)r=\left(c-\frac{64427}{10^{10}}\right)r .
\end{equation}
Since \(r\ge1\), Markov's inequality yields
\begin{equation}\label{success}
 \Prob(Y<cr)\ge1-\frac{\E Y}{cr}\ge\frac{64427}{279091000000}=:\eta .
\end{equation}
Choose an outcome with \(Y<cr\). It has
\(\tau^*(\G_S)<\tau^*(\G)\), so \(\G_S\subsetneq\G\). By induction on
the number of rectangles, combine \(S\) with a piercing set for
\(\G_S\) of size at most \(c\tau^*(\G_S)\), taking the empty set at
the base. The union costs less than \(c\tau^*(\G)\).
Finally \(cA=975.99797246<976\) and \(\nu(\G)\ge1\).
\end{proof}

\section{Consequences}

\subsection{A randomized construction}
\begin{corollary}\label{algorithm}
Given a nonempty family of \(n\) rectangles with rational endpoints,
a Las Vegas algorithm returns a piercing set of size less than
\(27.9091\,\tau^*(\F)\) in expected polynomial time. It solves
\(O(1+\log\tau^*(\F))\) linear programs in expectation.
\end{corollary}
\begin{proof}
Use the parameters of Theorem~\ref{main}. Start with \(\G=\F\)
and compute an optimal grid solution of cost
\(r\). At every nonempty state draw a fresh \(S\) as in
Lemma~\ref{estimate} and solve the grid LP of \(\G_S\), taking its cost
to be zero for the empty residual. If~\eqref{accept} fails, discard
\(S\) and retry from the same solution. Otherwise retain \(S\), set
\(\G\leftarrow\G_S\), and reuse the residual optimum. At the empty
family return the union of the retained sets. Each accepted step removes
at least one rectangle. The inequalities~\eqref{accept} telescope, so
every terminating run meets the size bound.

For a fixed nonempty state the expected number of attempts until
acceptance is at most \(1/\eta\), by~\eqref{success} and the
geometric series. We can bound the total number of LP solves more
closely by accounting also for the size of the decrease.
Write \(r_j\) for the optimum after \(j\) trials,
including rejections, and keep it at zero after termination.
Condition on the entire history through trial \(j\). At a nonempty
state, put \(Y=|S|+c\tau^*(\G_S)\) for the next draw. On acceptance
\(c r_{j+1}\le Y\). On rejection, \(c r_{j+1}=c r_j\le Y\).
Consequently~\eqref{price} gives
\[
 \E[r_{j+1}\mid\text{history}]\le (1-\eta)r_j .
\]
This also holds at the empty state. If \(L\) is the termination time,
then \(L>j\) implies \(r_j\ge1\). Thus
\[
 \Prob(L>j)\le\min\{1,r_0(1-\eta)^j\},\qquad
 \E L\le\left\lceil\frac{\log r_0}{\eta}\right\rceil+\frac1\eta.
\]
Indeed, after the displayed ceiling the geometric tail starts at most
at one. The algorithm terminates almost surely and uses at most
\(1+L\) LP solves.

Each grid LP has at most \(n^2\) variables and \(n\) covering inequalities
with zero-one coefficients. Exact rational LP optimization takes
polynomial time~\cite{lp}. A basic optimum has polynomial encoding
length by the determinant bound on square submatrices.
For a rational inclusion probability \(a/b\in(0,1)\), generate
\(\lceil\log_2 b\rceil\) independent fair bits. Retry if the resulting
integer is at least \(b\), and include the point if the retained integer
is less than \(a\). Each draw succeeds with probability greater than
\(1/2\). Probabilities zero and one require no random bits.
Thus, conditional on reaching any trial, its expected bit cost is
uniformly polynomial in the input length. Summing over the tail
probabilities above proves the time bound.
\end{proof}

\subsection{Weak nets}
A weak \(\varepsilon\)-net for a probability measure meets every
rectangle of mass at least \(\varepsilon\). Its points may lie outside
the support of the measure. For finitely supported measures,
\cite[Corollary~20]{anon} gives the bound \(\lfloor38/\varepsilon\rfloor\).
The strict bound in Theorem~\ref{main} also applies to general measures
by a compactness argument.

\begin{corollary}\label{weak}
For every Borel probability measure \(\mu\) on \(\R^2\) and every
\(0<\varepsilon\le1\), there is a weak \(\varepsilon\)-net for closed
bounded axis-parallel rectangles of size at most
\(\lceil 27.9091/\varepsilon\rceil-1\).
\end{corollary}
\begin{proof}
Put \(N=\lceil 27.9091/\varepsilon\rceil-1\). Consider any finite
nonempty family of rectangles each of measure at least \(\varepsilon\).
Partition the plane into the finitely many Borel sets defined by
membership in these rectangles. In every cell of positive measure
choose a representative and give it the mass of that cell divided by
\(\varepsilon\). This is a feasible fractional piercing of cost
\(1/\varepsilon\). Theorem~\ref{main} therefore gives a piercing set
of size at most \(N\).

Let \(K\) be the one-point compactification of \(\R^2\).
For each heavy rectangle \(R\), the tuples in \(K^N\) with at least
one coordinate in \(R\) form a closed set, since \(R\) is compact.
These closed sets have the finite intersection property by the first
paragraph, padding tuples by the point at infinity when necessary.
Compactness gives a tuple meeting every heavy rectangle. Discard
infinity and any repeated points.
\end{proof}

\subsection{A \texorpdfstring{\((p,q)\)}{(p,q)} consequence}
Let \(p\ge q\ge2\) be integers. Write
\(\mathrm{HD}_{\mathrm{rect}}(p,q)\) for the least piercing bound
valid for all finite families of at least \(p\) rectangles in which
every \(p\) members contain \(q\) with a common point. Keller's
Theorem~2 in~\cite{keller} gives equality with \(p-q+1\) for
\(q\ge15\,956\). Substituting the coefficient of Theorem~\ref{main}
in her sufficient condition gives the following threshold.

\begin{corollary}\label{pq}
For all integers \(p\ge q\ge1095\),
\(\mathrm{HD}_{\mathrm{rect}}(p,q)=p-q+1\).
\end{corollary}
\begin{proof}
Take \(C=976\). Theorem~\ref{main} gives
\(\tau\le C\nu\) for every family, including the empty one.
By Keller~\cite[Proposition~7, (2)]{keller}, it suffices to find
integers \(t\ge3\) and \(N=1093\) with
\(4t-7\le N\le 2C-1\) and
\[
 N(1-1/t)\ge C+4t-\frac{23}{4}-3H_t+\frac{11}{2t},
 \qquad H_t=\sum_{j=1}^t\frac1j .
\]
Set \(t=17\). The first two bounds on \(N\) hold, and
\(H_{17}\ge H_8+4/12+5/17=761/280+4/12+5/17>10/3\).
Hence the left side minus the right side exceeds \(9/68>0\). This gives the stated
range \(q\ge N+2\). For the lower bound take \(q\) rectangles with a
common point and \(p-q\) more, pairwise disjoint and disjoint from
the first group.
\end{proof}

\section{Formalization and discussion}
The \href{https://github.com/aniket-basu-roy/rectangle-piercing-lean/tree/65f5280ceed72e7a9c2ccf119d4fcd601847b429}{Lean~4.37.1 development}
is fixed at commit \code{65f5280ceed7}. Its independent
\href{https://github.com/aniket-basu-roy/rectangle-piercing-lean/blob/65f5280ceed72e7a9c2ccf119d4fcd601847b429/Challenge976.lean}{statement module}
uses endpoint inequalities over the reals. Distinct packed indices
must have a strict gap on at least one axis. The fractional infimum
ranges over all finite supports. The
\href{https://github.com/aniket-basu-roy/rectangle-piercing-lean/blob/65f5280ceed72e7a9c2ccf119d4fcd601847b429/Solution976.lean}{proof module}
establishes the following three statements for nonempty families.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Declaration & Bound in the notation of this paper\\
\midrule
\code{Piercing976.strict} & \(\tau<976\nu\)\\
\code{Piercing976.fractional} & \(\tau<(279091/10000)\tau^*\)\\
\code{Piercing976.transfer} & \(\tau^*\le(174853/5000)\nu\)\\
\bottomrule
\end{tabular}
\end{center}
The development imports the fractional coloring proof
of~\cite[Theorem~1]{cr} at
\href{https://github.com/aniket-basu-roy/coloring-rectangles-lean/tree/bd36a924481dc50afc0fbb19a821658514f3bddc}{commit \code{bd36a924481d}}.
The declaration \code{RectanglePiercing.gap976} proves the full chain
in Theorem~\ref{main}, and \code{RectanglePiercing.empty\_case}
handles the empty family. The
\href{https://github.com/aniket-basu-roy/rectangle-piercing-lean/actions/runs/52341455932/job/161885588991}{sandboxed Comparator run}
checked the three declarations above with the Lean kernel, con-ron,
and NanoDa.

The declaration \code{RectanglePiercing.sample\_binomial} proves
Lemma~\ref{momentLemma} for all \(d,q>0\).
The single-state result \code{RectanglePiercing.grid\_trial} gives
the acceptance probability, retry bound, and strict descent.
The analysis over successive trials, the running-time guarantee,
the weak-net argument, and the \((p,q)\) consequence are mathematical
deductions outside the three comparison statements.

\tagline{Further questions.}
The estimate~\eqref{tradeoff} bounds the fractional cost of the
residual family through its packing number. As observed in the
discussion following Question~22 of~\cite{anon}, a direct bound
would have to accommodate intersecting rectangles with positive
fractional packing weights. Can the witness count be adapted to
this setting? A second question is whether one can find a set
satisfying~\eqref{accept} deterministically in polynomial time with
\(c=27.9091\). The conditional-expectation approach of~\cite[Section~4]{gs}
suggests studying which witness configurations admit an efficiently
computable upper bound on the conditional residual cost.

\paragraph{AI assistance.}
OpenAI's ChatGPT and Codex were used extensively in developing and
checking the mathematical arguments, writing and testing the Lean
formalization, and drafting and revising this manuscript.

\begingroup\small
\bibliographystyle{plainnat}
\bibliography{references}
\endgroup
\end{document}